\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Concavity of measured heat},pdfauthor={Mack Grenfell},pdfsubject={Reversible semigroups, heat kernel estimates and communication complexity},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\usepackage{booktabs}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Concavity of measured heat\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 30 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
For a positivity-preserving self-adjoint contraction semigroup,
measure the heat between two nonnegative unit vectors at time $t$.
If the measurement is nonzero, its negative logarithm multiplied
by $t$ is concave as a function of $t^2$. This proves a conjecture
of Sa\u glam and gives the optimal second derivative bound. The
proof fixes a probability flow while changing its duration. We
also give a separate one-way protocol that contradicts the proposed
Gap Hamming Distance bound under minimum communication cost
and a lower-bound constant uniform in the error.\par
\endgroup

\section{Sa\u glam's continuous-time conjecture}\label{sec:saglam}

Sa\u glam \cite[Conjecture~VI.1, p.~977]{saglam} asked whether
$u(t)=\langle f,e^{t(S-I)}g\rangle$ satisfies
$t^2(\log u)''\ge 2\log u$ for symmetric substochastic $S$ and
nonnegative unit vectors $f,g$. The conjecture is numbered 6.1 in
the arXiv version. We prove the following stronger assertion.

\begin{theorem}\label{thm:saglam}
Let $A$ be a real symmetric matrix with nonnegative off-diagonal entries
and $\lambda_{\max}(A)\le0$. Let $f,g$ be nonnegative Euclidean unit
vectors. If $u(t)=\langle f,e^{tA}g\rangle$ is positive for one
$t>0$, it is positive for every $t>0$. Write $s(t)=-\log u(t)$.
Then
\[
 x\longmapsto \sqrt{x}\,s(\sqrt{x})\quad\text{is concave on }(0,\infty).
\]
Consequently
\begin{equation}\label{eq:sharp-time}
 |t s'(t)|\le s(t),\qquad
 t^2 s''(t)\le s(t)-t s'(t)\le 2s(t).
\end{equation}
The constant two in the final bound is optimal even for continuous-time
simple walk on finite cycles.
\end{theorem}

A symmetric substochastic $S$ gives such an $A=S-I$.
If the supports lie in disconnected components so that $u$ vanishes
identically, no assertion involving $\log u$ is defined.
All logarithmic statements concern positive times with nonzero
measurement. The finite-dimensional conjecture in the equivalent
form $t^2(uu''-(u')^2)\ge 2u^2\log u$ extends continuously to
zero measurements and time zero, setting $0^2\log0=0$.

\begin{proof}
Adding a scalar multiple of the identity makes $A$ entrywise nonnegative.
The exponential series then proves the support assertion, while the
spectral bound gives $u\le1$. First take $f,g$ strictly positive.

\paragraph{A variational identity.}
Use a time parameter $r\in[0,1]$ and keep $t>0$ as the duration.
For $i\ne j$ join $i$ to $j$ when $A_{ij}>0$.
Let $\mu(r)$ be a continuously differentiable curve of strictly
positive probability vectors, and let $J_{ij}(r)=-J_{ji}(r)$ be
continuous currents on these edges, zero elsewhere, with
\[
 \dot\mu_i=-\sum_j J_{ij}.
\]
For $c>0$ put
\[
 \Psi_t(J,c)=\sup_{z\in\mathbb R}
 \{Jz-2tc(\cosh z-1)\},\qquad
 c_{ij}=A_{ij}\sqrt{\mu_i\mu_j}.
\]
Define $D(a\Vert b)=\sum_i a_i\log(a_i/b_i)$ and interpret squares
and square roots of vectors coordinatewise. We claim that $s(t)$
is the minimum, over such curves and currents, of
\begin{align}
 \mathcal A_t(\mu,J)
 &=\tfrac12 D(\mu(0)\Vert f^2)+\tfrac12 D(\mu(1)\Vert g^2)
 \nonumber\\
 &\quad+\int_0^1\left[
 t\langle\sqrt\mu,-A\sqrt\mu\rangle
 +\sum_{i<j:\,A_{ij}>0}\Psi_t(J_{ij},c_{ij})\right]dr.
 \label{eq:variational-heat}
\end{align}
Here $\langle\sqrt\mu,-A\sqrt\mu\rangle\ge0$ by hypothesis.

To check the claim put $h(r)=e^{(1-r)tA}g$ and
$\theta_i=\log(h_i/\sqrt{\mu_i})$. In each supremum take
$z=\theta_j-\theta_i$. The current terms sum to
$\sum_i\dot\mu_i\theta_i$. The remaining terms in the integrand become
\[
 -t\sum_i \mu_i\frac{(Ah)_i}{h_i}=\sum_i\mu_i\frac{\dot h_i}{h_i},
\]
using $c_{ij}e^{\theta_j-\theta_i}=A_{ij}\mu_i h_j/h_i$.
Since $\sum_i\dot\mu_i=0$, this bounds the integrand below by
\[
 \frac{d}{dr}\sum_i\mu_i\log(h_i/\sqrt{\mu_i}).
\]
Integrating and adding the two endpoint terms gives
\[
 \mathcal A_t(\mu,J)\ge
 s(t)+D\left(\mu(0)\,\middle\Vert\,
          \frac{f h(0)}{u(t)}\right)\ge s(t).
\]
For equality take $k(r)=e^{rtA}f$ and
\[
 \mu_i=\frac{k_i h_i}{u(t)},\qquad
 J_{ij}=\frac{t A_{ij}}{u(t)}(k_i h_j-k_j h_i).
\]
These solve the continuity equation by differentiation, and
$\sum_i k_i h_i=u(t)$ by symmetry. Moreover
$J_{ij}=2tc_{ij}\sinh(\theta_j-\theta_i)$, so every supremum is attained
at our test value and the initial relative entropy vanishes.
This proves \eqref{eq:variational-heat}.

\paragraph{Changing the duration.}
Keep $\mu,J$ fixed. Each endpoint term multiplied by $t$ is concave
in $x=t^2$, and the quadratic form multiplied by $t^2$ is linear in
$x$. For the remaining term put $z=\operatorname{arsinh}(J/(2tc))$.
At fixed $J,c$ we have
\[
 \Psi_t=Jz-2tc(\cosh z-1),\qquad
 \partial_t\Psi_t=-2c(\cosh z-1),\qquad
 t^2\partial_t^2\Psi_t=J\tanh z.
\]
Hence
\[
 \frac{d^2}{dx^2}\bigl(t\Psi_t(J,c)\bigr)
 =\frac{t^2\partial_t^2\Psi_t+t\partial_t\Psi_t-\Psi_t}{4t^3}
 =\frac{J(\tanh z-z)}{4t^3}\le0.
\]
The admissible set in \eqref{eq:variational-heat} is independent of
$t$. Taking an infimum of concave functions proves concavity for
$t s(t)$ as a function of $t^2$. Approximate nonnegative $f,g$
by strictly positive unit vectors and pass to the pointwise limit.

A nonnegative differentiable concave function $F$ on $(0,\infty)$
satisfies $0\le xF'(x)\le F(x)$ by its tangent lines.
For $F(x)=t s(t)$ this gives $|ts'|\le s$. Differentiating once more,
$4t^3 F''(x)=t^2 s''+ts'-s\le0$. This proves \eqref{eq:sharp-time}.
\end{proof}

\paragraph{Sharpness.}
Take the cycle of length $4n^4$, simple walk of rate one, and two
point masses separated by $d=n^3$ steps. Write $s_n$ for the resulting
negative log measurement. Uniformly for $1\le a\le2$,
\[
 n^{-2}s_n(a n^4)\longrightarrow\frac1{2a}.
\]
Indeed the displacement on the line is the difference of independent
Poisson variables of mean $t/2$, $t=a n^4$. Chernoff's bound with
parameter $y=\operatorname{arsinh}(d/t)$ gives exponent
$-dy+t(\cosh y-1)=-d^2/(2t)+O(d^4/t^3)$.
For the matching lower estimate tilt by $y$. The new means
$te^{\pm y}/2$ differ by exactly $d$, so taking their integer parts
attains this difference with probability at least $c/t$ by Stirling's
formula. Undo the tilt. Other representatives on the cycle contribute
$O(e^{-c n^4})$ by the same exponential bound.

If $t^2s''\le C s$ held uniformly, it would also hold in variable $a$
for these rescaled functions. Multiply by any smooth nonnegative test
function compactly supported in $(1,2)$, integrate twice by parts
on the left, and pass to the limit. The function $1/(2a)$ satisfies
$a^2(1/(2a))''=2/(2a)$, forcing $C\ge2$.

\begin{corollary}\label{cor:saglam-general}
Let $(P_t)_{t\ge0}$ be a strongly continuous semigroup of
self-adjoint, positivity-preserving contractions on $L^2(X,m)$.
For nonnegative unit vectors $f,g$ set
$u(t)=\langle f,P_tg\rangle$.
If $u$ is positive at any positive time, it is positive at every
positive time, and all conclusions of Theorem~\ref{thm:saglam} hold.
In particular
\begin{equation}\label{eq:saglam-shift}
 (a/b)s(a)\le s(b)\le (b/a)s(a)\qquad(0<a\le b).
\end{equation}
\end{corollary}
\begin{proof}
The last inequality follows in finite dimensions from the first
derivative bound in \eqref{eq:sharp-time}. Thus under pointwise limits
of measurements, positivity at one positive time forces positivity at
all positive times. In that case the concavity passes to the limit.

Fix $\delta>0$ and set $B=P_\delta$. Use orthogonal projections $Q_n$
onto the spans of normalized indicators of finitely many pairwise
disjoint sets of finite positive measure, chosen to converge to the
identity on $f,g,Bg,B^2g,\ldots$. For example, approximate the first
$n$ functions to within $1/n$ by simple functions of finite-measure
support and use their common refinement. On the indicated finite
space $Q_n B Q_n$ is a symmetric entrywise nonnegative contraction.
Apply Theorem~\ref{thm:saglam} to $(Q_n B Q_n-I)/\delta$ there,
using normalized projections of $f,g$. At each fixed integer $k$,
$(Q_n B Q_n)^k Q_ng\to B^k g$ by induction and contraction.
The exponential series therefore gives pointwise convergence of the
measurements to those of
\[
 \exp(t(B-I)/\delta)
 =e^{-t/\delta}\sum_{k\ge0}\frac{(t/\delta)^k}{k!}P_{k\delta}.
\]
As $\delta\downarrow0$ this converges strongly to $P_t$, since
$\delta$ times a Poisson variable of mean $t/\delta$ converges in
probability to $t$ and the orbit is bounded and continuous.
The limit argument gives both positivity and concavity. By the
spectral theorem the orbit is smooth for positive times, so the
differential bounds follow as before.
\end{proof}

For a symmetric heat kernel $p_t$ satisfying the semigroup identity,
take $f,g$ to be normalized kernels at positive times $a,b$ from
$x,y$, respectively. Provided the diagonal factors are finite and
positive and the numerator is nonzero, the result applies to
\[
 u(t)=\frac{p_{t+a+b}(x,y)}
 {\sqrt{p_{2a}(x,x)\,p_{2b}(y,y)}}.
\]
This accounts for the normalization when a point mass is not in
$L^2$. On atoms of finite positive mass one can instead use normalized
indicators directly.

The same concavity and \eqref{eq:saglam-shift} hold for
$s(t)=-\log N(P_tf)$ for nonnegative unit $f$ whenever $N$ is a norm on real $L^2$ satisfying
$N(z)=N(|z|)$ and $N(z)\le\|z\|_2$.
Indeed $N(P_tf)$ is the supremum of the corresponding measurements
over nonnegative dual tests $g$ of $L^2$ norm at most one.
To see this use a norming functional for $N$, which is continuous in
$L^2$, and take the absolute value of its representing vector.
The resulting test is still dual feasible by testing against all
choices of signs. A non-unit test adds $-\log\|g\|_2\ge0$ to
the normalized cost, whose product with $t$ is concave in $t^2$.
Take the infimum of these costs, omitting identically zero
measurements. The ratio bounds pass to the infimum as well.

\paragraph{The variational precedent.}
The hyperbolic cosine action has an established role in large
deviations of reversible jumps \cite[Theorem~3.3 and (4.5)]{mpr}.
The current and force duality in \cite[(15)--(18)]{kjz}
and the account in \cite[\S3.2]{prst} give this structure explicitly.
For diffusion references, derivatives of the entropic cost with
fixed endpoint laws are studied in \cite{ct}. In the quadratic
action of \cite[\S5]{mtv} the cost of a fixed competitor is
affine in the squared noise parameter. Our measurement leaves
the endpoint laws free with two entropy penalties. For the
nonquadratic jump contribution the sign of $J(\tanh z-z)$ in
the duration calculation above supplies concavity. This feature
passes to general symmetric semigroups.

\section{The stated implication for Gap Hamming Distance}\label{sec:gap}

Sa\u glam \cite[Conjecture~V.3 and Theorem~VI.2]{saglam} proposed a
communication lower bound and stated that it follows from the heat
conjecture, referring to an analogy with Theorem~I.8 there.
We give an independent counterexample to the proposed bound.
Two conventions matter. We take the minimum over protocols of
worst-case bit cost subject to the specified error, as in the
fixed-round definition on p.~974. The unrestricted definition there
says maximum, which would allow unbounded padding. We also take the
implied constant in the lower bound to be uniform in the error.
Under these conventions the stated implication cannot hold.
The exact threshold problem of Theorem~I.8 has a different promise.

Alice and Bob hold $x,y\in\{0,1\}^n$. Under the promise
$d_H(x,y)\le k$ or $d_H(x,y)\ge k+\sqrt k$, they must tell which
holds. The proposed lower bound is $\Omega(k\log(1/\delta))$ bits
for worst-case error $\delta$ when $k<\delta n$.

\begin{proposition}\label{prop:gap}
For every sufficiently large integer $k$, all $n$ and $0<\delta\le1/3$,
put $L=\log(8/\delta)$. A one-way protocol uses
\[
 O(k\log L+\sqrt{k}\,L)
\]
bits. Private randomness adds at most $O(\log n+L)$ bits.
If $k<\delta n$ and $\log(1/\delta)\ge\sqrt k\log k$, the
shared-randomness bound has optimal order even with unrestricted
interaction.
\end{proposition}

The public cost is $o(k\log(1/\delta))$ whenever $k\to\infty$ and
$\delta\to0$. For example take $n=k^3$ and $\delta=1/k$. Even
privately the cost is $O(k\log\log k)$ against the proposed
$\Omega(k\log k)$. We do not determine the optimum in that example.

\begin{proof}
Parity bucketing is classical \cite[\S3]{huang}, and the number of
odd buckets is used for exact thresholds in \cite[Lemma~5.4]{bbg}.
Here we can tolerate many collisions by centering this number at
its mean and controlling the fluctuations.

Using shared randomness, independently assign each coordinate
uniformly to one of $m=\lceil256 k L e^{16L/\sqrt{k}}\rceil$ buckets.
Each party forms its vector of bucket parities. Write $w$ for the
bitwise difference of the two vectors. At Hamming distance $d$,
the weight of $w$ has the law of $W_d$, starting at zero and moving
from $i$ to $i-1$ with probability $i/m$, to $i+1$ otherwise.
Put $b=1-2/m$. Then
\[
 a_d=\mathbb E W_d=\frac m2(1-b^d).
\]
For $g=\lceil\sqrt k\rceil$ we have
$a_{k+g}-a_k=\sum_{i=k}^{k+g-1} b^i\ge\sqrt k/2$ since $b^{2k}\ge1-4k/m$. Take $a=(a_k+a_{k+g})/2$.

For $d\le2k$ we have $W_d-a_d=\sum_{i=1}^d b^{d-i}\xi_i$,
where $\xi_i=W_i-1-bW_{i-1}$ has conditional mean zero given the
past, modulus at most two and conditional variance at most
$4W_{i-1}/m\le4(i-1)/m$. The bound
$e^x\le1+x+x^2 e^{|x|}/2$ and successive conditioning give
\[
 \mathbb E e^{\pm\lambda(W_d-a_d)}
 \le\exp(4\lambda^2 e^{2\lambda}k^2/m).
\]
Take $\lambda=8L/\sqrt k$. The exponent on the right is at most $L$,
whereas $\lambda\sqrt k/4=2L$. Thus the chance of deviation by at
least $\sqrt k/4$ is at most $2e^{-L}=\delta/4$.

For each parity the laws of $W_d$ increase stochastically with $d$.
Indeed a coupling starting from zero and from a random state of law
$W_2$ preserves order because different states of the same parity
are at least two apart, and equal states can move together.
Hence the lower tail at any $d\ge k+g$ is bounded by that at $k+g$
or $k+g+1$. Both indices are at most $2k$ for large $k$.
It follows that the test $|w|\le a$ has error at most $\delta/4$
on every promised input.

It remains to perform the test with a short message.
Let $\mathcal B$ be the binary vectors of length $m$ and weight at
most $a$. Use an independent uniform binary matrix with $m$ columns
and $\ell=\lceil\log_2|\mathcal B|+\log_2(4/\delta)\rceil$ rows.
Alice sends its product with her parity vector over $\mathbb F_2$.
Bob adds the product with his own vector, obtaining the image of $w$,
and reports the near case if this lies in the image of $\mathcal B$.
For fixed $w\notin\mathcal B$, a union bound over $\mathcal B$
bounds the extra error by $|\mathcal B|2^{-\ell}\le\delta/4$.
Since $a\le k+g\le 2k$, we have
$|\mathcal B|\le (em/(2k))^{2k}$ by the binomial theorem.
This gives the stated bit count. The model permits unlimited local
computation.

For the private version choose a power of two $M$ between
$Cn/\delta^2$ and $2Cn/\delta^2$, with $C$ sufficiently large.
Draw $M$ independent public seeds. On each promised input Hoeffding's
inequality gives probability at most $\exp(-M\delta^2/2)$ that
empirical error exceeds $\delta$. A union bound over at most $4^n$
pairs gives a fixed list working for all pairs. Alice chooses an
index privately and sends it too.

For the lower bound take $q=\lfloor k/g\rfloor$, $r=k-gq$,
$N=\lfloor(n-r)/g\rfloor$. Repeat each bit of two length-$N$
strings $g$ times and append $r$ fixed mismatches, padding the
rest equally. This reduces the exact threshold $q$ versus $q+1$
to our gap. By Blais, Brody and Ghazi \cite[Theorem~1.2]{bbg}
the former requires at least
\[
 \Omega\left(\min\left\{\log\binom{N}{q},q\log(1/\delta)\right\}\right)
\]
even in information cost, which is bounded by communication.
Here $N\ge q/\delta-2$, $q\asymp\sqrt k$ and
$\binom Nq\ge(N/q)^q$. Thus the lower bound is
$\Omega(\sqrt k\log(1/\delta))$. At $\log(1/\delta)\ge\sqrt k\log k$
the first term of the upper bound is absorbed by the second,
since $(\log L)/L$ decreases for large $L$.
\end{proof}

A difficulty with a direct continuous-time analogy is that a rate-one
cube walk at time $k$ makes a Poisson number of flips with standard
deviation $\sqrt k$. For $n=k^3$ the probability of a repeated
coordinate is $O(1/k)$, so this one law places probabilities bounded
away from zero on both sides of the promise by the central limit
theorem. This observation is separate from the counterexample.

\noindent{\footnotesize Preprint generated by OpenAI Codex under
Mack Grenfell's direction. Independent AI reviews and numerical tests
cover selected arguments and identities. No human verification or
peer review is claimed.}
\end{document}